\documentclass[a4paper,11pt]{article}
\usepackage[margin=25.5mm,top=26.5mm,bottom=24mm,headheight=16pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage{amsmath,amssymb,xcolor}

\definecolor{ink}{RGB}{19,56,76}
\definecolor{teal}{RGB}{1,96,96}
\definecolor{mute}{RGB}{69,88,99}
\usepackage[unicode,bookmarksnumbered=true,colorlinks=true,citecolor=teal,urlcolor=teal,linkcolor=teal]{hyperref}
\hypersetup{pdftitle={Nonconvexity of the density-fixed adiabatic connection on bipartite Hubbard graphs at every rational filling},pdfsubject={Hubbard model; density-functional theory; adiabatic connection},pdfauthor={yong Li}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-1.65ex plus -.2ex minus -.2ex}{0.8ex}{\Large\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-1.15ex plus -.15ex minus -.1ex}{0.55ex}{\large\bfseries\color{ink}}}
\makeatother
\newcommand{\lead}[1]{\textbf{\color{ink}#1}\enspace}
\newcommand{\result}[1]{\par\smallskip\noindent\textbf{\color{teal}#1}\enspace}
\newcommand{\qedmark}{\unskip\nobreak\hfill\(\square\)}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\en}{\mathrm{ens}}
\newcommand{\pu}{\mathrm{pure}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\dg}{\partial_g}
\newcommand{\one}{\vec{1}}
\newcommand{\Dop}{\widehat D}
\newcommand{\eff}{\mathrm{eff}}

\newcommand{\refdoi}[2]{\href{https://doi.org/#1}{#2}}
\begin{document}
\setlength{\abovedisplayskip}{6.4pt plus .5pt minus .6pt}
\setlength{\belowdisplayskip}{6.4pt plus .5pt minus .6pt}
\setlength{\abovedisplayshortskip}{2.6pt}
\setlength{\belowdisplayshortskip}{4pt}

\linespread{1.095}\selectfont\setlength{\parskip}{5.35pt}
{\centering\fontsize{17.28}{21.6}\selectfont\bfseries\color{ink}
Nonconvexity of the density-fixed\\[2pt] adiabatic connection on bipartite\\[2pt] Hubbard graphs at every rational filling\par
}
\vspace{3pt}
{\centering\large\color{ink}yong Li\par}
\vspace{4pt}
\begin{list}{}{\setlength{\leftmargin}{9pt}\setlength{\rightmargin}{9pt}\setlength{\topsep}{1pt}}\item\relax
\normalsize
\lead{Abstract.} Uniform density does not force convexity of the ground-state adiabatic connection. At every rational filling strictly between zero and two electrons per site, we construct a finite connected vertex-transitive bipartite Hubbard graph with positive hoppings, zero external potential and a simple ground state. Its density stays uniform while the integrand has negative second derivative on an open interval. Away from half filling our construction has positive curvature at zero coupling for sufficiently large finite transverse hopping. We obtain the leading inverse-hopping law for the local inflection point. On the twelve-site prism the coefficient is 150336/2855 when the longitudinal hopping is set to one. A second construction permits equal hoppings and nonuniform density. Both can violate a proposed kinetic correlation bound. On graphs containing an induced unit six-cycle we also prove a negative third difference on an open density set for both pure and ensemble searches at every even particle count with at least six electrons and six holes.

{\color{mute}\textbf{Keywords:} Hubbard model; adiabatic connection; bipartite graphs; constrained search}
\end{list}

\section{Introduction}
At a prescribed density, the minimum internal energy is concave in the interaction strength. Its derivative is therefore nonincreasing, but its slope need not become less negative. This distinction underlies the convexity question for the density-functional adiabatic connection and a related bound on kinetic correlation energy \cite{seven}. The repulsive two-site Hubbard model is a useful test: extensive numerical work \cite{car,giar} and the analysis of Wu \cite[Sec.~S4]{wu} give a convex density-fixed integrand.

Takahashi et al.\ computed a weak-coupling series for the half-filled six-site ring \cite{taka}. Wu established the negative sign for the half-filled infinite chain and fitted the finite-ring sign \cite[Secs.~S5, S8]{wu}. Continuum Coulomb counterexamples have also been proposed \cite{wu,wang,yang}; Yang uses spectator electrons to transfer a third-difference violation \cite[Sec.~11]{yang}. We ask instead whether one can prescribe the filling and still keep all sites equivalent.

Theorem II answers yes: filled bands adjust the particle count while two active modes carry the curvature. Theorem I trades site equivalence for equal hoppings. Theorem III transfers the ring violation to interior densities. Section~\ref{sec:rev} proves a local sign reversal and computes its location in these uniform constructions. We distinguish this derivative result from mixed finite differences for Coulomb densities \cite[Sec.~S22]{wu}, also studied for two electrons \cite{n2}. Neither the effective rung repulsion \cite{kohno} nor the observation of inflections in finite-temperature double occupancy \cite{tanaka} is claimed here as new.

\clearpage
\linespread{1.15}\selectfont\setlength{\parskip}{6pt}

\section{Model and results}\label{sec:results}
On a finite simple graph with \(L\) sites we use spin-\(1/2\) fermions at fixed particle number \(N\), with no spin constraint. The filling is \(\rho=N/L\); half filling means \(\rho=1\). In units of a reference hopping, let \(g=\lambda U\), with the same \(U>0\) at every site. Write
\begin{equation}\label{ham}
\begin{aligned}
 H_g(v)&=T+g\Dop+\sum_i v_i\hat n_i,\qquad
 \Dop=\sum_i \hat n_{i\uparrow}\hat n_{i\downarrow},\\
 T&=-\sum_{\{i,j\}\in E,\sigma}t_{ij}
 (c^\dagger_{i\sigma}c_{j\sigma}+c^\dagger_{j\sigma}c_{i\sigma}),\qquad t_{ij}>0 .
\end{aligned}
\end{equation}
Here \(\hat n_i=\sum_\sigma\hat n_{i\sigma}\). The pure and ensemble constrained searches \cite{levy,penz,spin} minimize over normalized states and density matrices, respectively, with the same spin-summed site occupations:
\begin{equation}\label{F}
 F_g^\alpha[n]=\min_{\Gamma\mapsto n}\Tr\,\Gamma(T+g\Dop),\qquad
 \Tr(\Gamma\hat n_i)=n_i,\quad \alpha\in\{\pu,\en\}.
\end{equation}
In the pure case \(\Gamma\) has rank one. The relative interior of the density domain is \(\mathcal D_N^\circ=\{n:\sum_i n_i=N,\ 0<n_i<2\}\). If a pure ground state at \(v(g)\) realizes \(n\), both searches agree with \(E_g(v(g))-v(g)\cdot n\), by the variational principle. On a simple analytic branch, \(\dg F_g[n]=\langle\Dop\rangle_g\) by Hellmann--Feynman, since the two terms involving \(v'(g)\cdot n\) cancel. On this branch we omit \(\alpha\) and define
\begin{equation}\label{W}
 W_\lambda[n]=U\dg F_g[n]-C[n],\qquad
 W_\lambda''[n]=U^3\dg^3F_g[n]\quad(g=\lambda U).
\end{equation}
The reference \(C[n]\) is independent of \(\lambda\). The interaction in the integrand is \(U\Dop\), not \(g\Dop\). The first two theorems concern a simple ground state with analytic energy and an analytic realizing potential on a neighborhood of \([0,U]\), for some \(U>0\).

\result{Theorem I (equal hopping).} For each rational \(0<\rho<2\), some finite connected bipartite graph with all \(t_{ij}=1\) admits a fixed \(n\in\mathcal D_N^\circ\) at that filling and a finite potential path for which \(W_\lambda''[n]<0\) on a nonempty open subinterval of \((0,1)\). The density can be chosen nonuniform.

\result{Theorem II (uniform density; main result).} For every such \(\rho\), there exists a finite connected bipartite graph whose weight-preserving automorphisms act transitively on its sites. With positive, possibly unequal hoppings and \(v=0\), the density is \(n_i=\rho\) throughout the path and \(W_\lambda''[n]<0\) on a nonempty open subinterval of \((0,1)\).

\result{Theorem III (induced cycle).} Suppose a graph contains an induced six-cycle with unit hoppings. For every even \(6\le N\le2L-6\), there are \(u,h>0\) and a nonempty relatively open subset of \(\mathcal D_N^\circ\) on which, for both searches,
\begin{equation}\label{FD}
 \Delta_h^3 F_u^\alpha[n]:=F_{u+3h}^\alpha[n]-3F_{u+2h}^\alpha[n]+3F_{u+h}^\alpha[n]-F_u^\alpha[n]<0.
\end{equation}
In fact, \(u=h=1/4000\) suffices. No assumption on bipartiteness outside the cycle is needed. The graph in I or II may depend on \(\rho\); neither theorem concerns every graph.

\clearpage
\linespread{1.105}\selectfont\setlength{\parskip}{5.1pt}

\section{A finite ring and an analytic reduction}\label{sec:tools}
\result{Lemma 1 (ring).} Let \(E_6(g)\) denote the six-electron ground energy of a unit-hopping periodic six-cycle \(C_6\) at zero potential. On \(0<g\le10^{-3}\) its density is uniform and
\begin{equation}\label{neg}
 E_6'''(g)\le-\kappa g,\qquad \kappa=\frac{70586759}{12398054400}>0.
\end{equation}
\lead{Proof.} The spatial energies are \(-2,-1,-1,1,1,2\). Filling the negative orbitals with both spins gives a unique ground state of energy \(-8\) and gap 2 in the full fixed-\(N\) space. Uniqueness implies translation-invariant density. In the sector with three electrons of each spin, replacing \(c_{j\downarrow}\) by \((-1)^j c^\dagger_{j\downarrow}\) preserves \(T\) and sends \(\Dop\) to \(3-\Dop\). Thus \(f(g)=E_6(g)+8-3g/2\) is even near zero. Appendix~\ref{sec:det} gives an independent finite determinant check of the coefficients:
\begin{equation}\label{series}
 f(g)=-\frac{29}{288}g^2-\frac{2855}{5971968}g^4+O(g^6).
\end{equation}
To bound the derivative of the tail, note that \(\|\Dop-3I/2\|\le3/2\). For complex \(|g|\le1/2\), the spectrum of the centered Hamiltonian lies within \(3/4\) of the free spectrum by the resolvent series. The lowest disk stays isolated and contains one simple eigenvalue by continuation. Thus \(f\) is analytic there and \(|f|\le3/4\). Cauchy's estimate gives \(|[g^n]f|\le3\cdot2^n/4\). After three derivatives the bounds starting at \(n=6\) have successive ratio at most \(7g/2\). Hence
\[
 E_6'''(g)/g\le-2855/248832+5760g^2/(1-7g/2)\le-\kappa .
\]
This certifies an interval, not the location of an inflection point.\qedmark

\result{Lemma 2 (finite separation).} Let the finite Hermitian matrix \(M\ge0\) have a nonzero kernel with projector \(P\), isolated from its positive spectrum. Let \(K(g)\) be a finite Hermitian matrix analytic near \(g=0\). If \(PK(0)P\) on \({\rm ran}\,P\) has a simple ground state, the ground energy of \(M/z+K(g)\), \(z>0\), extends analytically to \((g,z)=(0,0)\). At \(z=0\) it equals the ground energy of \(PK(g)P\) on that subspace.

\lead{Proof.} For \(A=M+zK(g)\) integrate \((\xi I-A)^{-1}/(2\pi{\rm i})\) around a small fixed circle enclosing only the unperturbed zero cluster. The resulting projection \(P_z\) is jointly analytic by a convergent resolvent expansion. The map \(P_zP\) from \({\rm ran}\,P\) onto the cluster is invertible there, with inverse \((PP_zP)^{-1}P\). In these coordinates the low block of \(A/z\) is
\begin{equation}\label{compressed}
 z^{-1}(PP_zP)^{-1}P A P_zP=(PP_zP)^{-1}P K(g)P_zP ,
\end{equation}
since \(PM=0\). The right side is regular at zero. Its simple lowest root continues analytically by the implicit function theorem. The other low roots stay separated, while the upper cluster is bounded below by \(\operatorname{gap}(M)/z-\|K(g)\|\) for real \(z>0\). This proves the claim, including convergence of the first three \(g\)-derivatives on smaller compact intervals.\qedmark

\lead{Reduction in filling.} On a bipartite graph set \(c_{i\sigma}\mapsto\eta_i c^\dagger_{i\sigma}\) for both spins, with \(\eta_i=\pm1\) opposite across each edge. This leaves \(T\) unchanged and sends \(\Dop\) to \(\Dop+L-\hat N\). Consequently
\begin{equation}\label{ph}
 F_g^\alpha[2\one-n]=F_g^\alpha[n]+g(L-N).
\end{equation}
The potential changes sign. It therefore suffices to treat \(0<\rho\le1\) in I and II.

\clearpage
\linespread{1.09}\selectfont\setlength{\parskip}{4.9pt}

\section{Uniform density: proof of Theorem II}\label{sec:main}
\subsection{A twelve-site example}
Half filling follows from Lemma 1. To see how a different filling can inherit that sign, take the Cartesian product of \(C_6\) and a single edge, with six electrons. Each ring has hopping 1; each rung has hopping \(\tau\). The weights preserve site equivalence. The bonding and antibonding rung energies are \(-\tau\) and \(+\tau\). At large \(\tau\), subtracting \(-6\tau\) leaves a low subspace in which each electron occupies a bonding orbital.

{\centering\unitlength=1bp\relax\normalsize
\begin{picture}(423,107)
\put(0,0){\pdfliteral{q 1 J 1 j 0.02 0.43 0.44 RG 2.9 w 121 54 m 99 54 l S 0.075 0.196 0.266 RG 1.23 w 121 54 m 97.5 94.703 l S 0.075 0.196 0.266 RG 1.23 w 99 54 m 86.5 75.651 l S 0.075 0.196 0.266 RG 1.23 w 389 54 m 369 88.641 l S 0.02 0.43 0.44 RG 2.9 w 97.5 94.703 m 86.5 75.651 l S 0.075 0.196 0.266 RG 1.23 w 97.5 94.703 m 50.5 94.703 l S 0.075 0.196 0.266 RG 1.23 w 86.5 75.651 m 61.5 75.651 l S 0.075 0.196 0.266 RG 1.23 w 369 88.641 m 329 88.641 l S 0.02 0.43 0.44 RG 2.9 w 50.5 94.703 m 61.5 75.651 l S 0.075 0.196 0.266 RG 1.23 w 50.5 94.703 m 27 54 l S 0.075 0.196 0.266 RG 1.23 w 61.5 75.651 m 49 54 l S 0.075 0.196 0.266 RG 1.23 w 329 88.641 m 309 54 l S 0.02 0.43 0.44 RG 2.9 w 27 54 m 49 54 l S 0.075 0.196 0.266 RG 1.23 w 27 54 m 50.5 13.297 l S 0.075 0.196 0.266 RG 1.23 w 49 54 m 61.5 32.349 l S 0.075 0.196 0.266 RG 1.23 w 309 54 m 329 19.359 l S 0.02 0.43 0.44 RG 2.9 w 50.5 13.297 m 61.5 32.349 l S 0.075 0.196 0.266 RG 1.23 w 50.5 13.297 m 97.5 13.297 l S 0.075 0.196 0.266 RG 1.23 w 61.5 32.349 m 86.5 32.349 l S 0.075 0.196 0.266 RG 1.23 w 329 19.359 m 369 19.359 l S 0.02 0.43 0.44 RG 2.9 w 97.5 13.297 m 86.5 32.349 l S 0.075 0.196 0.266 RG 1.23 w 97.5 13.297 m 121 54 l S 0.075 0.196 0.266 RG 1.23 w 86.5 32.349 m 99 54 l S 0.075 0.196 0.266 RG 1.23 w 369 19.359 m 389 54 l S 0.075 0.196 0.266 rg 0.075 0.196 0.266 RG 1.1 w 124.65 54 m 124.65 56.016 123.016 57.65 121 57.65 c 118.984 57.65 117.35 56.016 117.35 54 c 117.35 51.984 118.984 50.35 121 50.35 c 123.016 50.35 124.65 51.984 124.65 54 c B 1 1 1 rg 0.075 0.196 0.266 RG 1.1 w 101.15 94.703 m 101.15 96.719 99.516 98.353 97.5 98.353 c 95.484 98.353 93.85 96.719 93.85 94.703 c 93.85 92.687 95.484 91.053 97.5 91.053 c 99.516 91.053 101.15 92.687 101.15 94.703 c B 0.075 0.196 0.266 rg 0.075 0.196 0.266 RG 1.1 w 54.15 94.703 m 54.15 96.719 52.516 98.353 50.5 98.353 c 48.484 98.353 46.85 96.719 46.85 94.703 c 46.85 92.687 48.484 91.053 50.5 91.053 c 52.516 91.053 54.15 92.687 54.15 94.703 c B 1 1 1 rg 0.075 0.196 0.266 RG 1.1 w 30.65 54 m 30.65 56.016 29.016 57.65 27 57.65 c 24.984 57.65 23.35 56.016 23.35 54 c 23.35 51.984 24.984 50.35 27 50.35 c 29.016 50.35 30.65 51.984 30.65 54 c B 0.075 0.196 0.266 rg 0.075 0.196 0.266 RG 1.1 w 54.15 13.297 m 54.15 15.313 52.516 16.947 50.5 16.947 c 48.484 16.947 46.85 15.313 46.85 13.297 c 46.85 11.281 48.484 9.647 50.5 9.647 c 52.516 9.647 54.15 11.281 54.15 13.297 c B 1 1 1 rg 0.075 0.196 0.266 RG 1.1 w 101.15 13.297 m 101.15 15.313 99.516 16.947 97.5 16.947 c 95.484 16.947 93.85 15.313 93.85 13.297 c 93.85 11.281 95.484 9.647 97.5 9.647 c 99.516 9.647 101.15 11.281 101.15 13.297 c B 1 1 1 rg 0.075 0.196 0.266 RG 1.1 w 102.65 54 m 102.65 56.016 101.016 57.65 99 57.65 c 96.984 57.65 95.35 56.016 95.35 54 c 95.35 51.984 96.984 50.35 99 50.35 c 101.016 50.35 102.65 51.984 102.65 54 c B 0.075 0.196 0.266 rg 0.075 0.196 0.266 RG 1.1 w 90.15 75.651 m 90.15 77.666 88.516 79.301 86.5 79.301 c 84.484 79.301 82.85 77.666 82.85 75.651 c 82.85 73.635 84.484 72.001 86.5 72.001 c 88.516 72.001 90.15 73.635 90.15 75.651 c B 1 1 1 rg 0.075 0.196 0.266 RG 1.1 w 65.15 75.651 m 65.15 77.666 63.516 79.301 61.5 79.301 c 59.484 79.301 57.85 77.666 57.85 75.651 c 57.85 73.635 59.484 72.001 61.5 72.001 c 63.516 72.001 65.15 73.635 65.15 75.651 c B 0.075 0.196 0.266 rg 0.075 0.196 0.266 RG 1.1 w 52.65 54 m 52.65 56.016 51.016 57.65 49 57.65 c 46.984 57.65 45.35 56.016 45.35 54 c 45.35 51.984 46.984 50.35 49 50.35 c 51.016 50.35 52.65 51.984 52.65 54 c B 1 1 1 rg 0.075 0.196 0.266 RG 1.1 w 65.15 32.349 m 65.15 34.365 63.516 35.999 61.5 35.999 c 59.484 35.999 57.85 34.365 57.85 32.349 c 57.85 30.334 59.484 28.699 61.5 28.699 c 63.516 28.699 65.15 30.334 65.15 32.349 c B 0.075 0.196 0.266 rg 0.075 0.196 0.266 RG 1.1 w 90.15 32.349 m 90.15 34.365 88.516 35.999 86.5 35.999 c 84.484 35.999 82.85 34.365 82.85 32.349 c 82.85 30.334 84.484 28.699 86.5 28.699 c 88.516 28.699 90.15 30.334 90.15 32.349 c B 0.075 0.196 0.266 rg 0.075 0.196 0.266 RG 1.1 w 392.65 54 m 392.65 56.016 391.016 57.65 389 57.65 c 386.984 57.65 385.35 56.016 385.35 54 c 385.35 51.984 386.984 50.35 389 50.35 c 391.016 50.35 392.65 51.984 392.65 54 c B 1 1 1 rg 0.075 0.196 0.266 RG 1.1 w 372.65 88.641 m 372.65 90.657 371.016 92.291 369 92.291 c 366.984 92.291 365.35 90.657 365.35 88.641 c 365.35 86.625 366.984 84.991 369 84.991 c 371.016 84.991 372.65 86.625 372.65 88.641 c B 0.075 0.196 0.266 rg 0.075 0.196 0.266 RG 1.1 w 332.65 88.641 m 332.65 90.657 331.016 92.291 329 92.291 c 326.984 92.291 325.35 90.657 325.35 88.641 c 325.35 86.625 326.984 84.991 329 84.991 c 331.016 84.991 332.65 86.625 332.65 88.641 c B 1 1 1 rg 0.075 0.196 0.266 RG 1.1 w 312.65 54 m 312.65 56.016 311.016 57.65 309 57.65 c 306.984 57.65 305.35 56.016 305.35 54 c 305.35 51.984 306.984 50.35 309 50.35 c 311.016 50.35 312.65 51.984 312.65 54 c B 0.075 0.196 0.266 rg 0.075 0.196 0.266 RG 1.1 w 332.65 19.359 m 332.65 21.375 331.016 23.009 329 23.009 c 326.984 23.009 325.35 21.375 325.35 19.359 c 325.35 17.343 326.984 15.709 329 15.709 c 331.016 15.709 332.65 17.343 332.65 19.359 c B 1 1 1 rg 0.075 0.196 0.266 RG 1.1 w 372.65 19.359 m 372.65 21.375 371.016 23.009 369 23.009 c 366.984 23.009 365.35 21.375 365.35 19.359 c 365.35 17.343 366.984 15.709 369 15.709 c 371.016 15.709 372.65 17.343 372.65 19.359 c B 0.02 0.43 0.44 RG 1.3 w 155 54 m 268 54 l S 0.02 0.43 0.44 rg 268 50 m 278 54 l 268 58 l f Q}}
\put(108,62){\makebox(0,0){\(\tau\)}}
\put(118,79){\makebox(0,0){\(1\)}}
\put(216,67){\makebox(0,0){\(\tau\to\infty\)}}
\put(216,39){\makebox(0,0){\footnotesize\color{teal}bonding mode retained}}
\put(349,54){\makebox(0,0){\(g/2\)}}
\put(74,2){\makebox(0,0){\normalsize\(L=12,\ N=6\)}}
\put(349,2){\makebox(0,0){\normalsize\(L_{\eff}=6,\ N=6\)}}
\end{picture}\par}
{\color{mute}\lead{Figure 1.} The two concentric hexagons form a prism. Thick radial edges carry hopping \(\tau\); open and filled vertices distinguish the two parts. The right-hand ring represents orbitals, not a deletion of physical sites.}

The bonding amplitude is \(1/\sqrt2\) on each end, so the projected repulsion is \(g/2\). Longitudinal hopping is unchanged. Lemma 2 gives \(E(g,\tau)+6\tau\to E_6(g/2)\) with three derivatives. At fixed sufficiently small \(g>0\), sufficiently large finite \(\tau\) gives negative curvature. Section~\ref{sec:rev} explains why the sign at zero is different.

\subsection{Designing the transverse spectrum}
Fix \(0<\rho=a/b<1\), with \(a,b\) positive integers. Put \(m=4b\), \(p=8a-1\). We seek \(4m\) transverse sites, \(p\) full bands and two active bands. Each band contains six spatial orbitals, so the required count is
\begin{equation}\label{count}
 L=24m,\qquad N=12p+12,\qquad N/L=(p+1)/(2m)=a/b.
\end{equation}
Use the finite group \(G=\mathrm Z_2\times\mathrm Z_{2b}\), whose orthonormal characters are
\[
 \chi_{kl}(u,v)=m^{-1/2}\exp\{2\pi{\rm i}(ku/2+lv/(2b))\}.
\]
Let \(S\) project onto the real character \(\chi_{1,0}\). Let \(P\) project onto \(\chi_{0,b}\) and \(2a-1\) conjugate pairs of nonreal characters. There are \(2(b-1)\) such pairs, so the choice is possible. These real, translation-invariant orthogonal projections annihilate constants, \(PS=0\), and \({\rm rank}\,P=4a-1\).

Put two copies of \(G\) on each side of a bipartite graph. With \(J_{2m}\) the all-ones matrix, set
\begin{equation}\label{B}
 B=3J_{2m}+I_2\otimes(2P+S),\qquad
 T_\perp=-\begin{pmatrix}0&B\\B&0\end{pmatrix}.
\end{equation}
Every entry of \(B\) is at least 1 since \(\|2P+S\|=2\). Translations, simultaneous exchange of the two copies on both sides, and exchange of sides preserve all weights and act transitively.

\clearpage
\linespread{1.00}\selectfont\setlength{\parskip}{3.55pt}

\subsection{The two active channels}
The three summands of \(B\) have mutually orthogonal ranges. Thus \(B\) is positive semidefinite, with nonzero eigenvalues \(6m,2,1\) of multiplicities \(1,2(4a-1),2\). The spectrum of \(T_\perp\) contains the positive and negative of each, together with zeros. In particular \(1+2(4a-1)=p\) modes lie below \(-1\). The \(-1\) eigenspace admits the orthonormal basis
\begin{equation}\label{phi}
 \phi_1=2^{-1/2}(\chi,0,\chi,0),\qquad
 \phi_2=2^{-1/2}(0,\chi,0,\chi),\qquad \chi=\chi_{1,0}.
\end{equation}
The four blocks are the two copies on the first side followed by the two on the second. The supports are disjoint and each has \(2m\) entries of equal modulus.

Form the Cartesian product with \(C_6\), with one-particle hopping \(T_{C_6}\otimes I+\tau I\otimes T_\perp\). The product is simple, connected and vertex-transitive. Adding the two factor colors modulo two gives a bipartition. Let \(\mu\) be the minimum of the many-body transverse hopping \(\widehat T_\perp\) at the \(N\) of \eqref{count}. Subtract \(\tau\mu\) from the Hamiltonian. In Lemma 2 take
\[
 M=\widehat T_\perp-\mu I,\qquad z=\tau^{-1},\qquad K(g)=\widehat T_{C_6}+g\Dop .
\]
In \(\ker M\) both spins fill all \(p\) lower bands; modes above \(-1\) are empty. Leaving this space costs at least one transverse unit. The twelve active electrons occupy
\[
 \mathcal H_{\rm act}=\bigoplus_{r=0}^{12}\mathcal H_1^{(r)}\otimes\mathcal H_2^{(12-r)},
\]
with superscripts denoting channel populations.

\subsection{Compressing the interaction}
Write \(\Pi\) for the kernel projection and \(x,y\) for ring and transverse coordinates. Site transitivity makes the diagonal of the lower-mode projector constant, equal to its rank divided by \(4m\), so the filled density per spin is \(c=p/(4m)\). In the compressed space,
\begin{equation}\label{local}
 \Pi\hat n_{xy\sigma}\Pi=cI+\sum_{j=1}^2|\phi_j(y)|^2\hat n_{xj\sigma}.
\end{equation}
The filled block gives its trace, the empty block vanishes and disjoint supports kill active cross terms. Here \(\Pi\hat n_{xy\uparrow}(1-\Pi)\hat n_{xy\downarrow}\Pi=0\): an up-spin operator cannot undo a down-spin hole in a full mode or a down-spin particle in an empty mode. Multiplying \eqref{local} and summing therefore gives
\begin{equation}\label{active}
 \Pi\Dop\Pi=24m c^2 I + c(\hat N_1+\hat N_2)+\frac{\Dop_1+\Dop_2}{2m}.
\end{equation}
Here \(\hat N_j,\Dop_j\) count electrons and double occupancies in channel \(j\); \(\sum_y|\phi_j(y)|^4=1/(2m)\). The first two terms are constant since \(\hat N_1+\hat N_2=12I\). Longitudinal hopping is diagonal in the transverse modes and its filled-band trace is zero.

At \(g=0\) all twelve negative spin orbitals fill, giving a unique state with gap 2. Channel numbers commute with the compression; their integer ground-state values stay six by continuity. Up to an affine term the limit is \(2E_6(g/(2m))\). At fixed sufficiently small \(g>0\),
\begin{equation}\label{limitII}
 \lim_{\tau\to\infty}\dg^3 E(g,\tau)=2(2m)^{-3}E_6'''(g/(2m))<0 .
\end{equation}
Lemma 2 gives a finite threshold for \(\tau\) that may depend on \(g\); no uniform strict sign down to zero follows. Simplicity and transitivity fix \(n_i=\rho\) at \(v=0\), so \(E=F\). Take \(U>g\) nearby. Continuity and \eqref{ph} finish the proof.\qedmark

\clearpage
\linespread{1.05}\selectfont\setlength{\parskip}{4.25pt}

\section{Equal hopping: proof of Theorem I}\label{sec:equal}
\subsection{Core and auxiliary sites}
Take \(0<\rho=a/b<1\). Color \(a\) disjoint six-cycles black and white, alternately, and add \(q=6(b-a)\) auxiliary sites split equally between the colors. Connect every auxiliary site to every core site of the opposite color. There are no other edges. All hoppings are one. The graph is connected and bipartite; \(N=6a\) and \(L=6b\). Add a potential \(VM\), where \(M\) counts electrons on the auxiliary sites. A common rotation by one step on all cycles together with a color exchange of the auxiliary sites is a symmetry. Together with ring permutations, even rotations and color-preserving auxiliary permutations, this gives transitivity separately on the core and the auxiliary set.

Write \(z=1/V>0\) and let \(\mathcal E(g,z)\) include the external energy. At \(M=0\) the compression is the sum of isolated rings. Their combined free ground state is simple with gap 2. Since each ring number commutes with the compressed Hamiltonian, it remains six for small \(g\). Lemma 2 gives a jointly analytic expansion
\begin{equation}\label{barrier}
 \mathcal E(g,z)=aE_6(g)-A(g)z+O(z^2).
\end{equation}
To determine \(A(0)\), use the normalized uniform vectors on the two core color classes and on the two auxiliary color classes. Only these vectors participate in core--auxiliary hopping. Taking symmetric and antisymmetric combinations gives two blocks with diagonal entries \((\mp2,V)\) and off-diagonal magnitude \(3\sqrt{a(b-a)}\). For large \(V\) only the lower root of the block starting at \(-2\) is occupied, by two electrons. The other occupied levels are unchanged. Thus
\begin{equation}\label{free}
 \mathcal E(0,z)=-8a+V+2-\sqrt{(V+2)^2+36a(b-a)},\qquad A(0)=18a(b-a)>0.
\end{equation}

\subsection{Restoring the density exactly}
Prescribe \(\langle M\rangle=s^2\) with \(s>0\) small and independent of \(g\). The Hellmann--Feynman identity gives \(s^2=-z^2\partial_z\mathcal E\). The direct equation is singular at \(z=0\). Instead solve
\begin{equation}\label{invert}
 s=z\sqrt{-\partial_z\mathcal E(g,z)},\qquad z=s\,r(g,s),\qquad r(g,0)=A(g)^{-1/2}.
\end{equation}
The right side of the first equality has \(z\)-derivative \(\sqrt{A(0)}>0\) at the origin. The analytic implicit function theorem gives the stated factorization with analytic positive \(r\). For fixed \(s>0\) the potential \(1/(sr)\) is finite. Symmetry and simplicity now force the same density at every coupling: \(1-s^2/(6a)\) per core site and \(s^2/q\) per auxiliary site. Both lie in \((0,2)\). Subtracting the external contribution gives
\begin{equation}\label{subtract}
 F_g[n_s]=\mathcal E(g,sr)-s/r=aE_6(g)-2s\sqrt{A(g)}+O(s^2).
\end{equation}
This expression extends analytically across \(s=0\). At fixed sufficiently small \(g_*>0\), its third \(g\)-derivative tends to \(aE_6'''(g_*)<0\). Fix a sufficiently small positive \(s\), then take \(U>g_*\) in the same neighborhood. The sign persists on an open interval. No infinite potential is used in the final graph.

At \(\rho=1\) one may break uniformity on \(C_6\) by adding \(vX\), \(X=\sum_j(-1)^j\hat n_j\). At the free point \(X\) couples occupied \(k\) to empty \(k+\pi\) with unit modulus and gaps \(4,2,2\) per spin. Second-order perturbation gives \(E_{vv}=-4(1/4+1/2+1/2)=-5\). Solve \(E_v=6\delta\) analytically for \(v\). Translation by two sites fixes \(n_j=1+(-1)^j\delta\); \(E-6v\delta\) retains negative third derivative at \(g_*\) for small nonzero \(\delta\). Equation~\eqref{ph} handles \(\rho>1\).\qedmark

\clearpage
\linespread{1.07}\selectfont\setlength{\parskip}{4.45pt}

\section{Induced cycles: proof of Theorem III}\label{sec:transfer}
\subsection{An exact boundary problem}
Set \(k=(N-6)/2\). Give each site of the induced cycle density 1, fill a set \(B\) of \(k\) exterior sites doubly and leave the remaining exterior sites \(A\) empty. Call this density \(n^*\). The bounds on \(N\) are exactly what makes this assignment possible. Let \(P_*\) project onto the sector with these exterior occupations. A state with density \(n^*\) is supported there: each nonnegative operator \(\hat n_i\) on \(A\) and \(2-\hat n_i\) on \(B\) has expectation zero.

Every hop touching the exterior vanishes under compression. Because the cycle is induced, no additional internal hopping remains. With \(H_g=T+g\Dop\), the compression of \(H_g\) is the six-electron ring Hamiltonian plus \(kg\). Its lowest vector has the required density by Lemma 1. For either search,
\[
 F_g^\alpha[n^*]=e_g^*:=E_6(g)+kg,\qquad 0<g\le10^{-3}.
\]
For \(u=h=1/4000\), integration three times yields
\begin{equation}\label{gamma}
 \begin{aligned}
 \Delta_h^3 F_u^\alpha[n^*]&=\int_{[0,h]^3}E_6'''(u+x+y+z)\,\dd x\,\dd y\,\dd z\\
 &\le-\kappa h^3(u+3h/2)=:-\gamma<0 .
 \end{aligned}
\end{equation}

\subsection{An interior open set common to both searches}
Let \(m\in\mathcal D_N^\circ\), \(n_\epsilon=(1-\epsilon)n^*+\epsilon m\) and \(K=\max_{0\le j\le3}\|H_{u+jh}\|\). For any admissible state at \(n_\epsilon\), the commuting defects in exterior occupations sum to at least \(I-P_*\). Thus
\begin{equation}\label{leak}
 p=\Tr[(I-P_*)\Gamma]\le
 \sum_{i\in A}n_{\epsilon i}+\sum_{i\in B}(2-n_{\epsilon i})\le 2(L-6)\epsilon.
\end{equation}
For \(p<1\), project a purification of \(\Gamma\) by \(P_*\otimes I\) and normalize. The overlap is \(\sqrt{1-p}\), so the trace norm of the difference of the two pure projectors is \(2\sqrt p\): the difference has trace zero, rank at most two and squared Hilbert--Schmidt norm \(2p\). Testing against \(H_g\otimes I\) gives the lower bound \(e_g^*-2K\sqrt p\) for the original energy, as \(e_g^*\) minimizes over the entire compressed space.

For the upper bound choose probabilities \(q_I\) on \(N\)-electron configurations realizing \(m\). Indeed, splitting each \(m_i\) equally between spin orbitals gives a vector in the unit cube with integer sum \(N\). Every vertex of this slice is binary: two fractional entries allow opposite variations, and one is impossible. A convex decomposition into vertices gives \(q_I\). For the boundary ground vector with coefficients \(c_I\), preserve its phases (arbitrary at zeros) and replace the moduli by
\[
 |\widetilde c_I|=\sqrt{(1-\epsilon)|c_I|^2+\epsilon q_I}.
\]
Number operators are diagonal, so this pure trial vector has density exactly \(n_\epsilon\). Its overlap with the boundary state is at least \(\sqrt{1-\epsilon}\); both minima are at most \(e_g^*+2K\sqrt{\epsilon}\). Put \(R=\max\{1,2(L-6)\}\). Since the absolute difference weights sum to 8, the change in \eqref{gamma} is at most \(16K\sqrt{R\epsilon}\). Fix
\begin{equation}\label{eps}
 0<\epsilon<\min\{1/R,\,\gamma^2/(256K^2R)\}.
\end{equation}
As \(m\) varies, the affine image of \(\mathcal D_N^\circ\) is nonempty and relatively open. The same four couplings work throughout it, for both searches.\qedmark

\clearpage
\linespread{1.095}\selectfont\setlength{\parskip}{5.1pt}

\section{Consequences and scope}\label{sec:scope}
\subsection{Kinetic correlation energy}
The proposed kinetic bound \cite{seven} has been studied for the half-filled chain \cite[Sec.~S6]{wu} and a periodic Coulomb system \cite{wang}. With \(F(g)=F_g[n]\) on either smooth branch, use the correlation-only reference and define the interaction, total and kinetic correlation energies by
\begin{equation}\label{corr}
 U_{\rm c}=U[F'(U)-F'(0)],\quad
 E_{\rm c}=F(U)-F(0)-UF'(0),\quad
 T_{\rm c}=E_{\rm c}-U_{\rm c}.
\end{equation}
Concavity of \(F\), an infimum of affine functions, gives \(U_{\rm c}\le0\). Twice integrating by parts yields the signed deviation from the proposed bound:
\begin{equation}\label{gap}
 \begin{aligned}
 T_{\rm c}-\tfrac12|U_{\rm c}|
 &=F(U)-F(0)-\tfrac U2\,[F'(0)+F'(U)]\\
 &=-\tfrac12\int_0^U g(U-g) F'''(g)\,\dd g .
 \end{aligned}
\end{equation}
Local negative curvature alone does not determine the sign of this integral. In our constructions we can control the entire small-coupling interval by first fixing \(U\) and only then choosing the separating parameter.

\result{Corollary.} At every rational filling in \((0,2)\), each of the two smooth constructions can be chosen so that \(T_{\rm c}>|U_{\rm c}|/2\) as well as \(W_\lambda''<0\) on a nonempty open interval.

\lead{Proof.} Take \(0<U\le10^{-3}\) small enough that the common analytic neighborhoods used above contain \([0,U]\). In II, subtract the transverse energy constant. In I, take the limit of \eqref{subtract}. In both cases the limiting function, up to an affine term, has the form \(A E_6(Bg)\), with \((A,B)=(2,1/(2m))\) in II and \((a,1)\) in I. At half filling use the ring itself, or take \(\delta\to0\) in the staggered construction. Equation~\eqref{neg} gives
\[
 -\tfrac12\int_0^U g(U-g)\,A B^3 E_6'''(Bg)\,\dd g
 \ \ge\ \frac{A\kappa B^4 U^4}{24}>0 .
\]
The left side of \eqref{gap} converges to this positive limiting deviation by analytic convergence. Simultaneously \(F'''(U/2)\) converges to a strictly negative value. Choose one finite parameter for which both strict signs hold and use \eqref{ph} for the complementary filling.\qedmark

\subsection{What the constructions do not imply}
For a differentiable energy with convex derivative, \(\Delta_h^3 F_u=\int_0^h\Delta_h^2 F'_{u+t}\,\dd t\ge0\). This explains the test used in III \cite{wu,yang}. Its failure does not supply a classical third derivative at a specified point. Nor does a density realized by a pure trial vector have to be the density of a nondegenerate ground state of a local potential. Theorem III does not assume either property.

Theorem II places the effective half-filled degrees of freedom on delocalized orbitals rather than on nearly frozen sites. Theorem I instead uses inequivalent sites and a density-restoring potential. Neither construction establishes a violation at every filling for an unweighted, vertex-transitive lattice, or a thermodynamic limit. In particular, the minimum hopping anisotropy required at a prescribed uniform density remains undetermined here. Appendix~\ref{sec:finite} gives only a sufficient threshold. The leading small-coupling curvature of the limiting model scales as \(-g/m^4\), not necessarily an observable effect at moderate hopping ratios.

\clearpage
\linespread{1.095}\selectfont\setlength{\parskip}{4.95pt}
\section{Curvature reversal at finite hopping}\label{sec:rev}
Write \(E_\tau(g)\) for the zero-potential energy. In this section we call \(E_\tau'''(g)\) the curvature, since \(W_\lambda''=U^3 E_\tau'''(g)\). We measure \(g\) and \(\tau\) in units of the longitudinal hopping. The location in \(\lambda\) is the location in \(g\) divided by \(U\).

\result{Proposition (local reversal).} Fix the prism of Sec.~4.1 or any one construction of Secs.~4.2--4.4 with \(0<a/b<1\). For \(z=1/\tau\) near zero there are constants \(A,B_*>0\) such that
\begin{equation}\label{rev}
 E_\tau'''(g)=A z-B_*g+O\big(z^2+|g|z+g^2\big),\qquad z\ge0 .
\end{equation}
For all sufficiently large finite \(\tau\) there is exactly one zero in a fixed small interval \(0<g<\delta\). The sign is positive below that zero and negative above it in the interval. Its location is
\begin{equation}\label{root}
 g_{\rm inf}(\tau)=\frac{A}{B_*\,\tau}+O(\tau^{-2}).
\end{equation}
This also holds at the complementary filling by \eqref{ph}. Neither global uniqueness nor a statement at half filling is intended. For the prism,
\begin{equation}\label{prism}
 A=\frac{29}{768},\qquad B_*=\frac{2855}{3981312},\qquad
 \frac{A}{B_*}=\frac{150336}{2855}.
\end{equation}

\lead{Reduction.} After subtracting the transverse constant, Lemma 2 gives a jointly analytic energy. At \(z=0\), \eqref{series} gives zero curvature at \(g=0\) and a strictly negative \(g\)-slope. Once \(A>0\) is proved, the implicit function theorem gives \eqref{root}; shrinking the rectangle keeps the \(g\)-slope negative. For fixed \(0<U<\delta\) and large enough finite \(\tau\), \(g_{\rm inf}<U\) and the ground state stays simple with uniform density throughout. Both iterated limits of \(E_\tau'''(g)\) are zero. It is the strict sign, not the value of the limit, that cannot be passed uniformly to \(g=0\).

\subsection{A pair of virtual antibonding particles}
On the prism let \(b,a\) denote bonding and antibonding operators, \(P_0\) the projection onto \(N_a=0\) and \(Q_0=I-P_0\). The shifted transverse term is \(2\tau N_a\). Summing over the two ends of each rung cancels terms odd in \(a,a^\dagger\), giving
\[
 P_0\Dop P_0=\Dop_b/2,\qquad
 Q_0\Dop P_0=\tfrac12\sum_x a^\dagger_{x\uparrow}a^\dagger_{x\downarrow}
 b_{x\downarrow}b_{x\uparrow}P_0 .
\]
The images for distinct rungs are orthogonal and have \(2N_a=4\); thus \(P_0\Dop Q_0\Dop P_0=\Dop_b/4\). Longitudinal hopping preserves \(N_a\). At bounded energy \(w\) the inverse of \(Q_0(H+6\tau-w)Q_0\) on its range starts with \(z(2N_a)^{-1}\). Thus the Schur complement gives the low operator, before subtracting \(w\),
\[
 T_b+\big(g/2-zg^2/16\big)\Dop_b+O(z^2).
\]
This interaction agrees to this order with Kohno's rung expansion \cite[Eq.~(19)]{kohno}. We do not extrapolate an isolated-rung approximation: the longitudinal hopping is fixed at one as \(g,z\to0\). Here the remainder is analytic in \((g,z,w)\) by a finite inverse expansion. The simple root at \(w=-8\) therefore gives \(E_\tau+6\tau=E_6(g/2-zg^2/16)+z^2R(g,z)\) with \(R\) analytic. Differentiating three times using \eqref{series} proves \eqref{prism}. Appendix~\ref{sec:cert} certifies one finite example.

\clearpage
\linespread{1.13}\selectfont\setlength{\parskip}{5.3pt}
\subsection{The third-order coefficient in the full space}
For the general construction, use plane waves on the group consisting of the ring, the side bit, the copy bit and \(G\) of Sec.~4.2. The transverse hopping is translation invariant on this product: the cross-side block is convolution on the copy bit and \(G\), and both directions have the same block. The side Fourier transform diagonalizes the exchange of sides. All momenta below add in the dual group.

At large \(\tau\) the free closed shell \(\Omega\) fills the same momenta for both spins. Write \(i,j\) for occupied and \(r,s\) for unoccupied momenta, in up, down order. The only off-diagonal excitations from \(\Omega\) created by \(\Dop\) are
\[
 I=(i,j;r,s),\quad i+j=r+s,\qquad
 \Delta_I=\varepsilon_r+\varepsilon_s-\varepsilon_i-\varepsilon_j>0.
\]
Indeed, \(\Dop=L^{-1}\sum_{k,l,q}c^\dagger_{k+q,\uparrow}c_{k,\uparrow}c^\dagger_{l-q,\downarrow}c_{l,\downarrow}\). Its zero transfer is constant in this spin sector. Choosing each excitation with the indicated bilinear order gives matrix element \(1/L\). Let \(V=\Dop-\langle\Omega,\Dop\Omega\rangle I_{\rm op}\), where \(I_{\rm op}\) denotes the identity.

To compute the matrix between excitations, write \(u_k(x)\) for the normalized plane wave at site \(x\), and \(\nu=N/(2L)\). For one spin, anticommuting the density through \(c_{r'}^\dagger c_{i'}\) gives the matrix element between \(i\to r\) and \(i'\to r'\):
\[
 \nu\delta_{ii'}\delta_{rr'}+\delta_{ii'}\overline u_r(x)u_{r'}(x)
       -\delta_{rr'}\overline u_{i'}(x)u_i(x).
\]
Multiply the two spin factors and sum over sites. The constant product is removed by centering; terms linear in the last two summands cancel by orthonormality. Each remaining product has zero net momentum whenever its two deltas hold. Thus for \(J=(i',j';r',s')\),
\begin{equation}\label{kernel}
 L V_{IJ}=K_{IJ}=\delta_{ii'}\delta_{jj'}+\delta_{rr'}\delta_{ss'}
                 -\delta_{ii'}\delta_{ss'}-\delta_{rr'}\delta_{jj'} .
\end{equation}
With intermediate normalization the first-order vector has components \(-1/(L\Delta_I)\). The third energy coefficient is its quadratic form in \(V\): indeed if \(x,y\) are the first two vectors and \(e_2\) the second energy coefficient, then \((H_0-E_0)y=-Vx+e_2\Omega\) and \((H_0-E_0)x=-V\Omega\), so \(\langle\Omega,Vy\rangle=\langle x,Vx\rangle\). Consequently
\begin{equation}\label{third}
 E_\tau'''(0)=\frac{6}{L^3}\sum_{I,J}\frac{K_{IJ}}{\Delta_I\Delta_J}.
\end{equation}

Call an excitation low if all four transverse momenta are active. All others are high: each such \(J\) has \(\Delta_J=\tau d_J+O(1)\), \(d_J\ge1\), since a filled band loses a particle or an empty band gains one. The low--low sum is zero: it is the third derivative for the compression \eqref{active}, which vanishes by the centered ring symmetry. The high--high sum is \(O(z^2)\) for each fixed graph. Hence
\begin{equation}\label{Across}
 A=\frac{12}{L^3}\sum_{I\ {\rm low}}\frac{S_I}{\Delta_I},
 \qquad S_I=\sum_{J\ {\rm high}}\frac{K_{IJ}}{d_J}.
\end{equation}

\clearpage
\linespread{1.105}\selectfont\setlength{\parskip}{5.0pt}
\subsection{Counting the cross terms}
Write a transverse momentum as \((s_0,d,h)\), where \(s_0,d\) are side and copy bits, and \(h\) is a character index of \(G\). The active pair is \((0,d,(1,0))\), obtained by Fourier mixing the two modes in \eqref{phi}. For \(h\) in the support of \(P\) in \eqref{B}, energies are \(-2,+2\) for \(s_0=0,1\), independently of \(d\), in transverse units. For \(h=(1,0)\) they are \(-1,+1\). For \(h=0\) they are \(-6m,+6m\) at \(d=0\) and both zero at \(d=1\). Other characters have energy zero.

Fix low \(I\) and put \(C=d_i+d_j=d_r+d_s\), \(D=d_i-d_s=d_r-d_j\) modulo two. In each positive term of \eqref{kernel} the free pair of transverse labels is
\[
 (s_0,d,h),\qquad(s_0,d+C,-h).
\]
For a high excitation neither member of this pair can be active, since one active label forces both to be active. For each ordered choice there are six longitudinal possibilities, since one momentum fixes the other. With energies \(e,e'\) the cost \(d_J\) is \(-2-e-e'\) for two holes and \(2+e+e'\) for two particles. The two negative terms instead pair a hole with a particle differing only by the copy shift \(D\). Only the \(-6m\) mode can move to an empty mode, and only if \(D=1\). Each such term then subtracts \(6/(6m)\).

The table gives contributions to \(S_I\), including the factor six. Put \(p_2=8a-2\). For example the \(P\)-modes provide \(p_2\) ordered choices at cost 2 for holes and \(p_2\) at cost 6 for particles. They are closed under inversion and copy exchange. In the \(h=0\) particle row at \(C=1\), the symmetric side is blocked by its filled constant mode; the other side pairs energies \(6m\) and zero in either order.
\begin{center}\normalsize
\begin{tabular}{lcc}\hline
Transverse contribution & \(C=0\) & \(C=1\)\\ \hline
\(P\): holes and particles & \(4p_2\)& \(4p_2\)\\
\(h=(1,0)\): particles & 3 & 3\\
Other \(h\ne0\): particles & \(12(m-4a-1)\)&\(12(m-4a-1)\)\\
\(h=0\): holes & \(6/(12m-2)\)&0\\
\(h=0\): particles & \(6+6/(12m+2)\)&\(12/(6m+2)\)\\
Both negative terms & \(-2D/m\)&\(-2D/m\)\\ \hline
\end{tabular}
\end{center}
In particular \(S_I\ge3p_2-2/m>0\). For each longitudinal excitation the eight allowed copy assignments give each pair \((C,D)\) twice. On a single ring the sum of inverse excitation gaps is \(36(29/288)=29/8\) by second-order perturbation and \eqref{series}. Averaging the table and using \eqref{Across} gives
\begin{equation}\label{abexact}
\begin{aligned}
 \overline S&=12m-16a-14+\frac3{12m-2}+\frac3{12m+2}+\frac6{6m+2}-\frac1m,\\
 A&=\frac{29\overline S}{1152m^3},\qquad B_*=\frac{2855}{1990656m^4}.
\end{aligned}
\end{equation}
Here \(B_*\) follows by differentiating the limiting energy in \eqref{limitII} once more. As a check, on the prism each low \(I\) couples to six high pairs of antibonding particles at cost 4 and to no other high term of \eqref{kernel}. Equation~\eqref{Across} gives \(12(29/8)(6/4)/12^3=29/768\). This proves the proposition for every allowed \(P\).\qedmark
\clearpage
\linespread{1.13}\selectfont\setlength{\parskip}{5.9pt}

\appendix
\setcounter{equation}{0}
\renewcommand{\theequation}{A\arabic{equation}}
\renewcommand{\theHequation}{app.\arabic{equation}}
\section{An exact certificate for the six-cycle}\label{sec:det}
The half-filled ring series predates this work \cite{taka}. We give the arithmetic needed for Lemma 1 so the sign does not depend on a numerical fit or an external coefficient table.

\lead{Orbit reduction.} Use configurations \(s=(A,B)\) of two three-element subsets of \(\{0,\ldots,5\}\), ordered by spin and then by site. There are \(\binom63^2=400\) configurations. Every allowed hop has matrix element \(-1\); even a hop across the boundary passes two fermions of the same spin. The configuration graph is connected since particles of either spin can be moved independently by nearest-neighbor exclusion hops. Perron--Frobenius applied to a sufficiently large shift of the negative Hamiltonian gives a unique strictly positive lowest vector in this sector.

Act simultaneously on both sets by \(j\mapsto\pm j+r\bmod6\), and allow exchange of the sets. These permutations preserve the matrix, so the positive vector is constant on their orbits. Grouping the 400 configurations gives 26 orbits. For a representative \(s=(A,B)\) of orbit \(i\), let \(m_{ij}\) count all allowed one-particle hops into orbit \(j\). Define the row-sum quotient and its determinant by
\begin{equation}\label{quot}
 \begin{aligned}
 Q_{ij}(z,g)&=\big[16+(2|A\cap B|-3)g-z\big]\delta_{ij}-2m_{ij},\\
 P(z,g)&=\det Q(z,g),\qquad z(g)=2(E_6(g)+8)-3g .
 \end{aligned}
\end{equation}
The quotient represents \(2(H_g+8I)-3gI-zI\) on the invariant space of orbit-constant vectors. Hence \(P(z(g),g)=0\) near zero. The root at \((0,0)\) is simple by the free closed shell.

\lead{Integer interpolation.} Both degrees of \(P\) are at most 26. An explicit recipe for the following table is to evaluate \eqref{quot} on \(\{0,\ldots,26\}^2\) and use the polynomial identity
\[
 P(z,g)=\sum_{i,j=0}^{26}
 (\Delta_z^i\Delta_g^j P)(0,0)\binom zi\binom gj ,
 \qquad c_{ij}=\frac{[z^ig^j]P}{[z]P}.
\]
Here \(\Delta\) denotes unit forward difference. The values at each integer point require no eigenvalue solver. Determinants can be evaluated by fraction-free elimination; the 729 values determine the polynomial uniquely. At \(z=0\) the constant and linear terms in \(g\) vanish. For reproducibility we give the unnormalized linear coefficient in \(z\), followed by the normalized entries:
\[
 [z]P=-562927089546723765465907200000,
\]
\begin{equation}
 \begin{aligned}
 c_{02}&=29/144,& c_{03}&=1769/68040,&c_{11}&=122/945,\\
 c_{04}&=-30284239/1045094400,&c_{12}&=-906779/1814400,&c_{20}&=-3515/2016 .
 \end{aligned}
\end{equation}
By evenness write \(z(g)=\alpha g^2+\beta g^4+O(g^6)\). Matching coefficients gives
\begin{equation}
 \alpha=-c_{02},\qquad c_{03}+\alpha c_{11}=0,\qquad
 \beta=-c_{04}-\alpha c_{12}-\alpha^2 c_{20}=-2855/2985984 .
\end{equation}
Dividing by two gives \eqref{series}. The cubic coefficient of the double occupancy per site, \(E_6'(g)/6\), is \(-2855/8957952\), consistent with the fitted negative sign in Ref.~\cite[Sec.~S8]{wu}.

\clearpage
\linespread{1.08}\selectfont\setlength{\parskip}{4.65pt}
\setcounter{equation}{0}
\renewcommand{\theequation}{B\arabic{equation}}
\renewcommand{\theHequation}{ab.\arabic{equation}}
\section{One finite threshold for two inequalities}\label{sec:finite}
In Secs.~4.2--4.4 put \(N=96a\), \(m=4b\), \(0<a/b<1\). The following sufficient condition gives both negative curvature at \(\lambda=1/2\) and the strict kinetic inequality of Sec.~7.1:
\begin{equation}\label{finite}
 U=\frac1{2N},\qquad \tau>2+\frac{288m^4 N^4}{\kappa}.
\end{equation}
For the complementary filling use the same parameters, with \(N\) here counting holes, by \eqref{ph}. This is a conservative bound, not a minimum anisotropy.

\lead{Free gap.} Subtract \(\tau\mu\) as in Sec.~4.3 and center the interaction:
\[
 H=\tau M+\widehat T_{C_6}+g(\Dop-NI/4),\qquad Q=I-\Pi .
\]
For \(\tau\ge3\) the free ground energy is \(-16\) with gap 2. Indeed the highest occupied and lowest vacant active levels before shifting are \(-\tau-1,-\tau+1\). The filled bands end at most at \(-2\tau+2\); the upper bands start at least at \(-2\). Thus a hole in a filled band or a particle in an upper band costs at least \(\tau-1\), including direct transitions between these bands. The free Hamiltonian commutes with \(\Pi\).

\lead{Uniform energy estimate.} For complex \(|g|\le1/N\), the perturbation has norm at most \(1/4\) since \(0\le\Dop\le NI/2\). The full and compressed roots \(\epsilon_\tau,\epsilon_\infty\) continued from \(-16\) remain simple and analytic and satisfy \(|\epsilon+16|\le1/4\): the free resolvent expansion isolates a rank-one cluster in each problem. Denote the diagonal blocks by \(H_\Pi,H_Q\), acting on their own subspaces.

On \(|w+16|=1/2\), \(\|(w-H_\Pi)^{-1}\|\le4\). Throughout the closed disk,
\[
 \|(w-H_Q)^{-1}\|\le(\tau-1-1/2-1/4)^{-1}\le(\tau-2)^{-1}.
\]
Both off-diagonal blocks have norm at most \(1/4\), so the Schur correction \(\Sigma(w)=\Pi H Q(w-H_Q)^{-1} QH\Pi\) has norm at most \(1/[16(\tau-2)]\). The function \((w-\epsilon_\infty)(w-H_\Pi)^{-1}\) is analytic after removing the simple pole. Its norm on the boundary is at most \(3\), hence also inside by the maximum principle applied to scalar matrix elements between unit vectors. At \(w=\epsilon_\tau\) the Schur equation has a nonzero projected vector. Acting on it with the pole-removed resolvent gives
\begin{equation}\label{estimate}
 |\epsilon_\tau-\epsilon_\infty|\le\frac3{16(\tau-2)} .
\end{equation}
If the roots coincide this bound is immediate. No normality of the perturbed blocks was used.

\lead{Third derivative and integral.} The shifts are affine. On \(0\le g\le U\), Cauchy's derivative estimate with radius \(1/(2N)\) bounds the third derivative of the difference by \(d=9N^3/(\tau-2)\). Since \(g/(2m)\le10^{-3}\), Lemma 1 and \eqref{limitII} yield
\[
 E_\tau'''(g)\le -c g+d,\qquad c=\frac{\kappa}{8m^4}.
\]
Condition \eqref{finite} says \(d<cU/2\). Therefore \(E_\tau'''(U/2)<0\) and \eqref{gap} gives
\[
 T_{\rm c}-\tfrac12|U_{\rm c}|\ge \frac{cU^4}{24}-\frac{dU^3}{12}>0 .
\]
Conversely, if a sufficiently large finite \(\tau\) is fixed first, \eqref{gap} and \eqref{rev} give \(-E_\tau'''(0)U^3/12+O(U^4)<0\) for this deviation as \(U\downarrow0\). Thus the choice of parameters matters for the integrated inequality as well.

\clearpage
\linespread{1.075}\selectfont\setlength{\parskip}{4.5pt}
\setcounter{equation}{0}
\renewcommand{\theequation}{C\arabic{equation}}
\renewcommand{\theHequation}{acert.\arabic{equation}}
\section{A finite prism certificate}\label{sec:cert}
Fix \(L=12,N=6,\tau=10^6\) and \(U=1/2500\). Put \(g_*=U/2=1/5000\). In these units
\begin{equation}\label{finiteprism}
 E_\tau'''(0)>0,\qquad E_\tau'''(g_*)<-5.95\times10^{-8}.
\end{equation}
We give an exact rational recipe to verify the signs without differentiating numerical eigenvalues. This example does not use the large-\(\tau\) remainder in \eqref{rev}.

\lead{Basis and interaction.} Label each orbital by \(k=(j,d)\in\mathrm Z_6\times\mathrm Z_2\), ordered by \(j+6d\), with energy \(-2\cos(2\pi j/6)+(2d-1)\tau\). For each spin occupy \((0,0),(1,0),(5,0)\) to form \(\Omega\), the unique free ground vector in the full six-electron space. Its energy is \(e_0=-8-6\tau\) and its gap is 2. Spin numbers are conserved, so the continued root can be computed in the three-up, three-down sector.

For each pair of occupied triples, take every nonzero momentum \(q\). Move one up orbital \(k\) to \(k+q\) and one down orbital \(l\) to \(l-q\); skip occupied destinations. Multiply \(1/12\) by the two fermionic signs, each \((-1)^p\) where \(p\) counts occupied orbitals strictly between source and target in that spin list. Sum repeated destinations. This is \(V=\Dop-9I/12\) in this sector. All denominators are rational.

\lead{Finite recurrence.} Let \(R\) be zero on \(\Omega\) and diagonal with entry \(1/(e_0-E_s^0)\) on each other free determinant \(s\). Write \(E_\tau(g)=\sum e_jg^j\). With \(x_0=\Omega\) and intermediate normalization, equating powers in the eigenvalue equation gives, for \(j\ge1\),
\[
 x_j=R\Big(Vx_{j-1}-\sum_{k=2}^{j-1}e_k x_{j-k}\Big),\qquad
 e_{j+1}=\langle\Omega,Vx_j\rangle .
\]
In particular \(e_1=9/12\). With \(x=x_1,\ y=x_2\), self-adjointness of \(R,V\) yields the shorter evaluation
\[
\begin{aligned}
 e_2&=\langle\Omega,Vx\rangle,\quad e_3=\langle x,Vx\rangle,\quad
 e_4=\langle x,Vy\rangle-e_2\|x\|^2,\\
 e_5&=\langle y,Vy\rangle-2e_2\langle x,y\rangle-e_3\|x\|^2 .
\end{aligned}
\]
The real vectors \(x,y\) have 73 and 1217 nonzero entries. The resulting integer comparisons, with \(P_*=6e_3+24e_4g_*+60e_5g_*^2\), are
\[
 37760<10^{12}(6e_3)<37761,\qquad -105660<10^{12}P_*<-105659 .
\]
\lead{Tail.} Center instead at \(3I/2\) for the norm estimate. As in Lemma 1, the isolated eigenvalue displacement on \(|g|\le1/2\) is at most \(3/4\). Evenness is not needed. From order six the differentiated coefficient bounds have ratio at most \(7g_*/2\). Hence
\[
 |E_\tau'''(g_*)-P_*|\le\frac{5760g_*^3}{1-7g_*/2}<46113\times10^{-12}.
\]
This proves \eqref{finiteprism}. The gap and site symmetry ensure the same fixed density at both couplings and in between. The certificate establishes a sign change, not its global uniqueness.
\clearpage
\linespread{1.045}\selectfont\setlength{\parskip}{4pt}

\pdfbookmark[1]{Reproducibility and references}{endmatter}\section*{Reproducibility and provenance}
Appendices A and C specify exact arithmetic checks. We also checked the transverse sum in \eqref{abexact} for 190 projector choices at 31 reduced fillings below one with denominator at most ten. These finite checks do not replace the proofs. No experimental data are used.

An OpenAI language model assisted in developing the constructions, proofs, checks and literature review, and generated most of the text. No part of the mathematical contribution has been checked and understood by a human. No Lean verification is claimed.

Intended license: \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
\renewcommand{\refname}{References}
\begingroup
\fontsize{10}{12.5}\selectfont
\setlength{\parskip}{0pt}

\endgroup

\end{document}